\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\kol}{\mathcal{K}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\co}[1]{\overline{#1}}
\newcommand{\rev}[1]{#1^{\mathrm{R}}}
\newcommand{\cost}{\kappa}

\title[Letter frequencies in the Kolakoski sequence]{The lower and upper letter frequencies in the\\ Kolakoski sequence lie between 0.49998 and 0.50002}
\author{Johnny Paglino}
\thanks{Independent. ORCID: \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $f(N)$ be the proportion of the letter 2 among the first $N$ terms of the
Kolakoski sequence $1,2,2,1,1,2,1,2,2,1,\dots$. We give a computer-assisted proof that
\[
0.49998\le\liminf_{N\to\infty} f(N)\le\limsup_{N\to\infty} f(N)\le 0.50002 .
\]
Whether the limit exists and equals $1/2$, as Keane asked, remains open. The proof
follows the sequence through 29 successive run-length expansions at once and assigns a
cost to each letter read. A finite search shows that a segment of positive cost cannot
stay positive for long if every nonempty suffix of the six letters before it has cost at most zero. A
lemma turns this into an upper bound for the cost of every segment, and a telescoping sum
turns that into the bound for $f$. The search covers all $2^{29}$ states for each of two signs.
It was completed by two different programs, one of them inside a formal proof in Lean.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Definitions and result}
The Kolakoski sequence
\[
  \kol=k_1k_2k_3\ldots=1,2,2,1,1,2,1,2,2,1,\ldots
\]
is the sequence over $\{1,2\}$ that begins with $1$ and equals its own sequence of run
lengths \cite{Oldenburger,Kolakoski}. That is, $k_1=1$, the runs of $\kol$ alternate between the letters $1$ and $2$,
starting with $1$, and run number $i$ has length $k_i$. For $n\ge0$ put
\[
  P(n)=k_1+\dots+k_n,\qquad
  \Delta(n)=\#\{i\le n:k_i=2\}-\#\{i\le n:k_i=1\}.
\]
The first $n$ runs of $\kol$ cover exactly its first $P(n)$ letters. The proportion of the
letter $2$ among the first $N$ letters is
\begin{equation}\label{eq:freq}
  f(N)=\frac12+\frac{\Delta(N)}{2N}.
\end{equation}

\begin{theorem}[computer-assisted]\label{thm:main}
We have
\[
  0.49998\le\liminf_{N\to\infty}f(N)\le\limsup_{N\to\infty}f(N)\le0.50002 .
\]
The same bounds hold for the proportion $1-f(N)$ of the letter $1$.
\end{theorem}

The proof has a part on paper (Sections~\ref{sec:smooth}--\ref{sec:transfer}) and a finite
computation (Sections~\ref{sec:program} and~\ref{sec:results}). The computation was completed twice for each sign, by a C++ program and by a
different program inside a formal proof of Theorem~\ref{thm:main} in Lean~4. That proof trusts the Lean compiler.
Section~\ref{sec:availability} says exactly what has been checked.

\subsection{What the theorem does not give}
Keane~\cite{Keane} asked whether the frequency of each letter is $1/2$. This is open, and so is the
existence of the frequency. Theorem~\ref{thm:main} proves neither. It also gives no rate of convergence to a
limit, and no explicit $N$ from which $f(N)$ lies in the stated interval. The proof does show that $f(N)$ leaves the interval by at most $O(\log N/N)$. It is a statement about the prefixes of $\kol$, not about
all smooth words (defined in Section~\ref{sec:smooth}), because the proof needs a starting point that we find on
$\kol$ itself.

\subsection{Earlier bounds}
Table~\ref{tab:history} lists bounds that hold without assuming that the frequency exists.

\begin{table}[ht]
\caption{Bounds for the lower and upper limiting frequency of a letter in $\kol$. The last column is the half-width of the interval around $1/2$.}
\label{tab:history}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Interval & Half-width\\
\midrule
Bordell\`es and Cloitre 2011 \cite{BC} (by hand) & $\frac12\pm0.021704$ & $\approx2.2\cdot10^{-2}$\\
Chv\'atal 1993 \cite{Chvatal} & $[0.49916,\,0.50084]$ & $\approx8.4\cdot10^{-4}$\\
Rao 2012 \cite{Rao}, Nilsson 2014 \cite{Nilsson} & $[0.49992,\,0.50008]$ & $\approx8.0\cdot10^{-5}$\\
Earlier version of this work \cite{Repo}, 18 December 2026 & $[0.499975,\,0.500025]$ & $2.5\cdot10^{-5}$\\
Theorem~\ref{thm:main} & $[0.49998,\,0.50002]$ & $2.0\cdot10^{-5}$\\
\bottomrule
\end{tabular}
\end{table}

Chv\'atal writes $d$ generations of run-length sequences under each other. From this he
builds a finite graph on $2^d$ vertices such that $\kol$ is, after a finite prefix, an infinite
walk in the graph. The upper density of a letter is then at most the largest proportion of that letter on a cycle. For $d=22$ this is
$616904/1231743<0.50084$. Rao and Nilsson carried this computation further. Rao used iterated transducers. The table on his page
\cite{Rao} gives $455920839/911696379=0.5000796\ldots$ for his transducer $T_{33}$, which corresponds to Chv\'atal's graph for $d=34$. Nilsson \cite{Nilsson} describes this correspondence, credits Rao for the
transducers, reports the same fraction, and notes that the bound does not need the frequency to exist. The lower ends in these rows follow by exchanging the two letters.
Bordell\`es and Cloitre prove
$\abs{f(N)-\frac12}\le0.0217036+6/N$ for every $N$. Kupin and Rowland~\cite{KR} prove
$\abs{f-\frac12}\le17/762$ under the assumption that the limit $f$ exists.

The present proof belongs to this line: it also bounds a density by walks through a finite set of run-length states, and the
machine of Section~\ref{sec:machine} is an iterated transducer.
There are three differences. The costs of all generations are added, not only the last one is counted. A search over
walks of positive cost replaces the cycle of largest proportion. And the search uses a
few letters of the past. The earlier version~\cite{Repo} added the costs of 15 of its 28 generations, already had the search over walks
of positive cost, and used no past. To our knowledge, the
interval in Theorem~\ref{thm:main} is the smallest one known. Our search of the literature was
not exhaustive.

\subsection{Idea of the proof}
Fix a sign $\sigma=\pm1$ and an integer $q\ge2$, and put
\[
  F(n)=q\sigma\Delta(n)-n .
\]
If $F(N)\le C(1+\log N)$ for both signs, then $\abs{\Delta(N)}\le N/q+O(\log N)$, and by~\eqref{eq:freq}
$f$ stays within $1/(2q)+o(1)$ of $1/2$. We take $q=25000$, so that $1/(2q)=0.00002$.

Read $\kol$ letter by letter, and expand each letter through $d=29$ generations. The total
of $q\sigma\Delta-(\text{length})$ over everything written is the \emph{cost}. Let $A(x)$ be the cost
of the first $x$ letters. We look for positions $a_0<a_1<\cdots$ with bounded gaps at which $A$ does
not increase. If the next such position after $a$ were far away, then $A$ would stay above $A(a)$ for
a long time. The input during this time would be a word with a strong local property, and a finite search
shows that no such word exists. So $A(y)-A(x)$ is bounded above for all $x\le y$. Applied to $x=a$, $y=P(a)$, the sum
over the generations telescopes and leaves $F(P^{30}(a))-F(P(a))$. This compares $F$ at a large position with
$F$ at a much smaller one, and iteration gives the logarithmic bound.

\section{Smooth words}\label{sec:smooth}

For a finite word $w$ over $\{1,2\}$ without three equal consecutive letters, let $D(w)$ be the
word of its run lengths, where a run of length $1$ at either end of $w$ is left out. An end run of length $2$ is
kept. If $w$ is a single run of length $1$, then $D(w)$ is empty. The word $w$ is
\emph{smooth} if none of $w,D(w),D^2(w),\dots$ contains three equal consecutive letters. Since $D$ shortens every
nonempty word, the sequence ends at the empty word. Smooth words go back to Dekking~\cite{Dekking}.

\begin{lemma}\label{lem:smooth}
Every factor of a smooth word is smooth. The reversal of a smooth word is smooth. Every finite
factor of $\kol$ is smooth.
\end{lemma}

\begin{proof}
Let $u$ be a factor of a word $w$ without three equal consecutive letters. An interior run of $u$ is a complete run of
$w$ and is interior in $w$. An end run of $u$ of length $2$ is a complete run of $w$. So every run
that $D(u)$ keeps is a run that $D(w)$ keeps, and these runs are consecutive. Hence
$D(u)$ is a factor of $D(w)$. Induction on the length gives the first claim. The second
holds because $D$ commutes with reversal. Now let $w$ be a factor of $\kol$. Its interior runs and
its end runs of length $2$ are complete runs of $\kol$, so $D(w)$ is a word of consecutive run lengths of $\kol$,
that is, a shorter factor of $\kol$. No factor of $\kol$ has three equal consecutive letters. Induction
on the length gives the third claim.
\end{proof}

\section{The machine and its costs}\label{sec:machine}

\subsection{States and transitions}
Fix the number $d$ of stages. A \emph{state} is a word $s=(c_1,\dots,c_d)$ over $\{1,2\}$. The entry
$c_j$ is the letter that stage $j$ will write next. There are $2^d$ states. When a stage with letter $c$ reads a
letter $x\in\{1,2\}$, it writes $x$ copies of $c$ and then changes its letter to the
other one, $\co c=3-c$. Stage $1$ reads the input. Stage $j+1$ reads what stage $j$ writes, letter by letter. Reading an input word
$w$ from the state $s$ thus produces words $w_1,\dots,w_d$, where $w_j$ is written by stage $j$, and a new state,
which we call $s\cdot w$.

For a word $v$ let $\abs v$ be its length and $\Delta(v)$ the number of its 2s minus the number of its 1s. Fix a sign $\sigma\in\{1,-1\}$ and an integer $q\ge2$. The
\emph{cost} of reading $w$ from $s$ is the integer
\[
  \cost_s(w)=\sum_{j=1}^{d}\bigl(q\sigma\Delta(w_j)-\abs{w_j}\bigr).
\]
Costs add up along the input:
\begin{equation}\label{eq:add}
  \cost_s(vw)=\cost_s(v)+\cost_{s\cdot v}(w).
\end{equation}
Reading one letter makes stage $j$ write at most $2^j$ letters. So the cost of a single letter,
from any state, is at most $R$ in absolute value, where
\[
  R=(q+1)2^{d+1}.
\]

\subsection{Reading the sequence itself}
Let $\mathbf 1=(1,\dots,1)$, let $s_x=\mathbf 1\cdot k_1\cdots k_x$ be the state after the first
$x$ letters of $\kol$, and let $A(x)=\cost_{\mathbf 1}(k_1\cdots k_x)$. We write $P^j$ for the $j$-fold iterate of $P$.

\begin{lemma}\label{lem:tower}
Started at $\mathbf 1$ with input $k_1\cdots k_x$, stage $j$ writes $k_1k_2\cdots k_{P^j(x)}$. Hence
\begin{equation}\label{eq:A}
  A(x)=\sum_{j=1}^{d}F(P^j(x)),\qquad F(n)=q\sigma\Delta(n)-n,
\end{equation}
and entry $j$ of $s_x$ is $1$ if $P^{j-1}(x)$ is even, and $2$ if it is odd.
\end{lemma}

\begin{proof}
A stage that starts with the letter $1$ and reads $k_1\cdots k_n$ writes the first $n$ runs of
$\kol$, which are its first $P(n)$ letters. Afterwards it has changed its letter $n$ times. Apply this with
$n=x,P(x),P^2(x),\dots$.
\end{proof}

\subsection{Reading backwards}
For a state $s$ let $\co s$ be the state with every entry exchanged. Let
$\rev w$ be the reversal of a word $w$.

\begin{lemma}\label{lem:reverse}
Let $s'=s\cdot w$. Then $\co{s'}\cdot\rev w=\co s$, and reading $\rev w$ from $\co{s'}$ writes at each stage the
reversal of what reading $w$ from $s$ writes there. In particular
$\cost_{\co{s'}}(\rev w)=\cost_s(w)$. For given $w$ the map $s\mapsto s\cdot w$ is a bijection
of the states.
\end{lemma}

\begin{proof}
Consider one stage with letter $c$ that reads $w=x_1\cdots x_n$. If $n=0$ there is nothing to prove. It
writes $n$ runs of lengths $x_1,\dots,x_n$ with alternating letters, the first of which is $c$. Its final letter $c'$ is the opposite of the letter of
the last run. So a stage that starts at $\co{c'}$ and reads $x_n\cdots x_1$ writes the same runs in the
reverse order. It changes its letter $n$ times, as before, so it ends at $\co c$. The next stage therefore reads the reversal of what it read before, and
induction on the stage gives the first two claims. Equal lengths and equal $\Delta$ give equal costs. The state $s$ is determined by
$s'$ and $w$, so the map is injective, and the set of states is finite.
\end{proof}

By Lemma~\ref{lem:reverse} and~\eqref{eq:add}, the costs of the last letters before a state can be computed from that
state. If $u=u'u''$ leads from $s_0$ to $s$, then
\begin{equation}\label{eq:past}
  \cost_{s_0\cdot u'}(u'')=\cost_{\co s}(\rev{(u'')}) .
\end{equation}

\section{The passage lemma with a finite past}\label{sec:passage}

Fix integers $h\ge1$ and $m\ge1$.

\begin{definition}\label{def:bad}
A \emph{bad triple} is a triple $(s,u,v)$ of a state $s$ and words $u,v$ over $\{1,2\}$ with $\abs u=h$,
$\abs v=m$, such that
\begin{enumerate}
\item[(i)] the word $uv$ is smooth;
\item[(ii)] $\cost_{\co s}(y)\le0$ for every nonempty prefix $y$ of $\rev u$;
\item[(iii)] $\cost_s(y)>0$ for every nonempty prefix $y$ of $v$.
\end{enumerate}
Hypothesis $\mathrm{H}(d,q,\sigma,h,m)$ says that there is no bad triple.
\end{definition}

By~\eqref{eq:past}, condition (ii) says that every nonempty suffix of $u$ has cost at most $0$ when $u$ is
read so that it ends at the state $s$.

\begin{definition}
An integer $a\ge h$ is \emph{admissible} if $A(a)\le A(a-j)$ for $j=1,\dots,h$.
\end{definition}

\begin{lemma}[passage lemma]\label{lem:passage}
Assume $\mathrm H(d,q,\sigma,h,m)$, and let $a_0$ be admissible. Then
\begin{equation}\label{eq:passage}
  A(y)-A(x)\le(2m+a_0)R\qquad\text{for all integers }0\le x\le y .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: a next stop exists.} Let $a$ be admissible. We claim that there is a $b$ with $a<b\le a+m$ and $A(b)\le A(a)$. Suppose not.
Put $u=k_{a-h+1}\cdots k_a$, $v=k_{a+1}\cdots k_{a+m}$ and $s=s_a$. The word $uv$ is a factor of $\kol$, so it is
smooth by Lemma~\ref{lem:smooth}. The suffix of $u$ of length $j$ has cost $A(a)-A(a-j)\le0$
along $\kol$. By~\eqref{eq:past} this is (ii). The prefix of $v$ of length $i$ has cost $A(a+i)-A(a)>0$ for
$1\le i\le m$. This is (iii). So $(s,u,v)$ is a bad triple, a contradiction.

\emph{Step 2: the next stop is admissible.} Let $b$ be the least integer $b>a$ with $A(b)\le A(a)$. We show
$A(b)\le A(i)$ for $b-h\le i<b$. This covers all conditions for $b$, and $b>a\ge h$.
\begin{itemize}
\item If $a<i<b$, then $A(i)>A(a)\ge A(b)$, because $b$ is the least choice.
\item If $i=a$, then $A(i)=A(a)\ge A(b)$.
\item If $b-h\le i<a$, then $a-h<b-h\le i<a$. So $A(i)\ge A(a)$, because $a$ is admissible, and
$A(a)\ge A(b)$.
\end{itemize}
A tie $A(b)=A(a)$ is allowed: it is a stop, and all three cases include it.

\emph{Step 3: all segments.} Starting at $a_0$ and repeating Steps 1 and 2 we get stops
$a_0<a_1<a_2<\cdots$ with $a_{i+1}-a_i\le m$ and $A(a_0)\ge A(a_1)\ge\cdots$. Let $0\le x\le y$. If no
stop lies in $[x,y]$, then $y<a_0$ or both $x$ and $y$ lie between two neighbouring stops. So
$y-x\le\max(a_0,m)$ and $A(y)-A(x)\le\max(a_0,m)R$. Otherwise let $a_i$ be the first and $a_k$ the last
stop in $[x,y]$. Then $a_i-x\le\max(a_0,m)$, $y-a_k\le m$ and $A(a_k)\le A(a_i)$. Hence
\[
  A(y)-A(x)=\bigl(A(y)-A(a_k)\bigr)+\bigl(A(a_k)-A(a_i)\bigr)+\bigl(A(a_i)-A(x)\bigr)
  \le mR+0+\max(a_0,m)R .
\]
In both cases the right side is at most $(2m+a_0)R$.
\end{proof}

\begin{remark}
The past makes the search smaller, since condition (ii) removes many states $s$ and words $v$. The price is that one admissible
position has to be known. On an input whose cost tends upwards there might be none.
\end{remark}

\section{From the machine to the frequency}\label{sec:transfer}

\begin{lemma}\label{lem:growth}
For every $n\ge1$ we have $P(n)-2\ge\frac43(n-2)$.
\end{lemma}

\begin{proof}
Among any three consecutive letters of $\kol$ there is a $2$, so $P(n)\ge n+\floor{n/3}$. Write
$n=3k+r$ with $r\in\{0,1,2\}$. Then $n+\floor{n/3}=4k+r$, and
$\frac43(n-2)+2=4k+\frac{4r-2}{3}\le4k+r$, since $r\le2$.
\end{proof}

\begin{proposition}\label{prop:transfer}
Assume $\mathrm H(d,q,\sigma,h,m)$, and assume that an admissible integer $a_0$ exists. Then there is a
constant $C$ with
\[
  q\sigma\Delta(N)\le N+C(1+\log N)\qquad(N\ge1).
\]
In particular $\limsup_{N\to\infty}\sigma\Delta(N)/N\le1/q$.
\end{proposition}

\begin{proof}
Let $a\ge1$. Take $x=a$ and $y=P(a)\ge a$ in~\eqref{eq:passage}. By~\eqref{eq:A} the left side is
\[
  \sum_{j=1}^{d}\bigl(F(P^{j+1}(a))-F(P^{j}(a))\bigr)=F(P^{d+1}(a))-F(P(a)) .
\]
Let $N\ge1$. The map $P^{d+1}$ is strictly increasing and fixes $1$. So there is exactly one $a\ge1$ with
$P^{d+1}(a)\le N<P^{d+1}(a+1)$. Since $P(n')-P(n)\le2(n'-n)$ for $n\le n'$, the two ends differ by at most $2^{d+1}$. The
function $F$ changes by at most $q+1$ when its argument changes by $1$. Put $M=P(a)$. Then
\begin{equation}\label{eq:step}
  F(N)\le F(M)+C_0,\qquad C_0=(2m+a_0)R+(q+1)2^{d+1}.
\end{equation}
By Lemma~\ref{lem:growth}, applied $d$ times,
\begin{equation}\label{eq:shrink}
  M-2\le\bigl(\tfrac34\bigr)^d\bigl(P^{d+1}(a)-2\bigr)\le\bigl(\tfrac34\bigr)^d(N-2).
\end{equation}
Now start with $N\ge3$ and repeat the step from $N$ to $M$ until the value is at most $2$. By~\eqref{eq:shrink} this takes at
most $1+\log N/(d\log\frac43)$ steps. Each step costs at most $C_0$ by~\eqref{eq:step}, and
$F(1),F(2)\le q$. This proves $F(N)\le C(1+\log N)$, which is the claim.
\end{proof}

By~\eqref{eq:freq}, Proposition~\ref{prop:transfer} for both signs gives
\begin{equation}\label{eq:final}
  \frac12-\frac1{2q}\le\liminf_{N\to\infty}f(N)\le\limsup_{N\to\infty}f(N)\le\frac12+\frac1{2q}.
\end{equation}
The sign $\sigma=1$ gives the upper bound and $\sigma=-1$ the lower one. Because the stages are counted together, exchanging the letters is not a symmetry
of the costs, and both signs have to be computed. For $q=25000$ the bounds are $0.49998$ and $0.50002$. So
Theorem~\ref{thm:main} follows from the next statement.

\begin{proposition}[computer-assisted]\label{prop:comp}
Let $d=29$, $q=25000$, $h=6$ and $m=4096$. For $\sigma=1$ and for $\sigma=-1$, Hypothesis
$\mathrm H(d,q,\sigma,h,m)$ holds. The integer $6$ is admissible for $\sigma=1$, and $8$ is
admissible for $\sigma=-1$.
\end{proposition}

\section{The computation}\label{sec:program}

This section describes the program in enough detail to write another one. The program has a table and a
search. Figure~\ref{fig:code} shows the search.

\subsection{States as integers and the table}
The state $(c_1,\dots,c_d)$ is stored as the integer $\sum_{j}(c_j-1)2^{d-j}$. The first stage is the
highest bit, and a set bit means the letter $2$. Exchanging all entries is the complement of all $d$ bits. The
table holds, for each state $s$ and each letter $x$, the next state $s\cdot x$ and the cost $\cost_s(x)$. It is built by
adding a new first stage to a smaller machine. Let the table for $d-1$ stages be given, and let the new stage have the letter
$c$. Put $g=q\sigma-1$ if $c=2$ and $g=-q\sigma-1$ if $c=1$. This is the cost of one letter written by the new stage. For a state $r$ of the smaller machine let
$r'=r\cdot c$ and $r''=r'\cdot c$. Then
\begin{align*}
(c,r)\cdot1&=(\co c,r'),&\cost_{(c,r)}(1)&=g+\cost_r(c),\\
(c,r)\cdot2&=(\co c,r''),&\cost_{(c,r)}(2)&=2g+\cost_r(c)+\cost_{r'}(c).
\end{align*}
The table for $0$ stages has one state and costs $0$. For $d=29$ there are $2^{30}$ entries. Each is packed into 64 bits: 29 bits for the state and
35 bits for the signed cost.

\subsection{The smoothness test}\label{sec:rec}
The search builds words letter by letter and must know after each letter whether the word is still smooth. For a
prefix $w$ the program keeps, for each level $i=0,1,2,\dots$, only the last run of $D^i(w)$. There are seven values: the word $D^i(w)$ is empty;
its last run is a single letter $1$ or $2$ and is also its first run; its last run is a single
letter $1$ or $2$ and is not its first run; its last run is $11$ or $22$. When level $i$ receives a letter $x$:
\begin{itemize}
\item if the level is empty, it stores $x$ as a first run, and nothing more happens;
\item if the last run is the single letter $x$, it becomes $xx$, and level $i+1$ receives $2$;
\item if the last run is $xx$, the word is rejected;
\item if the last run has the other letter, $x$ becomes the last run, not the first. If the old
run was single and not the first run, level $i+1$ receives $1$. Otherwise it receives nothing: a first single run is left out by $D$, and a
double run has been reported already.
\end{itemize}
A new word starts with all levels empty, and level $0$ receives its letters. After each letter, level $i+1$ has received exactly the letters of $D(D^i(w))$. Indeed, $D$
leaves out a last run of length $1$, and this run has not been reported; it keeps a last run
of length $2$, and this run was reported when it became double. So a prefix is rejected exactly when it is not
smooth. The program has room for 40 levels and stops with an error if more are needed.

\subsection{The search}
Take a state $s$, and look for the bad triples $(s,u,v)$. The program proceeds in three phases, with a number $t<m$. We used $t=5$.
\begin{enumerate}
\item It extends $v$ from the empty word to $t$ letters, forwards from $s$. It keeps $v$ only if every prefix has positive cost and $v$ is smooth.
\item For each such $v$ it reads the past, from the letter next to the cut outwards. That is, it reads $\rev u$ from
$\co s$. It keeps $u$ only if every partial cost is at most $0$ and $uv$ is smooth. It stops at $h$ letters.
\item For each pair $(u,v)$ it goes on extending $v$ forwards, with the stored state and cost from phase 1. It keeps
$v$ only if the cost is positive and $uv$ is smooth. If a word $v$ of length $m$ is reached, the pair is \emph{open}, and the run
has failed.
\end{enumerate}

\begin{figure}[ht]
\begin{minipage}{0.95\textwidth}
\small
\begin{verbatim}
next[s][x], cost[s][x]   the table;   co(s) = complement of s
smooth(w)                the test of Section 6.2

for every state s:  first(s, s, 0, empty word)

first(s, z, c, v):                     # z = state after v, c = its cost
    if |v| = t:  past(co(s), 0, empty word, v, z, c);  return
    for x in {1,2}:
        c' = c + cost[z][x]
        if c' > 0 and smooth(vx):  first(s, next[z][x], c', vx)

past(r, b, u, v, z, c):                # r = state, b = cost, backwards
    if |u| = h:  gate += 1;  forward(z, c, u, v);  return
    for x in {1,2}:
        b' = b + cost[r][x]
        if b' <= 0 and smooth(xuv):  past(next[r][x], b', xu, v, z, c)

forward(z, c, u, v):
    if |v| = m:  stop, the hypothesis is not proved
    for x in {1,2}:
        c' = c + cost[z][x]
        if c' > 0 and smooth(uvx):
            live += 1;  longest = max(longest, |v|+1)
            forward(next[z][x], c', u, vx)
\end{verbatim}
\end{minipage}
\caption{The search. In \texttt{forward} it is enough to store the record of Section~\ref{sec:rec} for the word $uv$ and to update it by one letter.}
\label{fig:code}
\end{figure}

The program that we used has the same logic but another order. It treats 4096 states at a time and goes through
the words by length. In phases 1 and 2 it uses a tree of the
possible words, computed beforehand. In phase 2 it tests the reversal of $uv$, which is allowed by Lemma~\ref{lem:smooth}.

\subsection{Why a finished run proves the hypothesis}\label{sec:why}
Suppose that $(s,u,v)$ is a bad triple. Every prefix of $v$ has positive cost, every prefix of $\rev u$ has cost at most $0$
from $\co s$, and every factor of $uv$ is smooth by Lemma~\ref{lem:smooth}. So no test in the three phases removes it, and the search from $s$ reaches
$v$ at length $m$. Therefore, if the search has been carried out for all $2^d$ states and no word of length $m$ was reached,
$\mathrm H(d,q,\sigma,h,m)$ holds. The state $s$ runs over all states, whether or not $\kol$ reaches them. The following points
make sure that the program does what the text says.

\emph{Ties.} A word $v$ with a prefix of cost exactly $0$ is dropped, and a past with a partial cost exactly $0$ is kept. This is
what (ii) and (iii) require.

\emph{Integers.} All arithmetic is exact. A packed cost must lie in $[-2^{34},2^{34})$. The program tests this for each of the
$2^{30}$ entries and stops with an error if it fails. A path of the search has at most $h+m=4102$ letters, so its cost is less
than $4102\cdot2^{34}<2^{47}$ in absolute value and fits into a signed 64-bit integer. The program also looks for the first admissible position, and reads at most $10^6<2^{20}$ letters for this. The
cost stays below $2^{54}$ there. The counters are tested for overflow.

\emph{Storage.} If a list of words becomes too long, if memory is refused, or if the smoothness test needs too many levels, the
program stops with an error. It never shortens a list.

\emph{Coverage.} The states are divided into $2^{17}$ blocks of $4096$ consecutive ones. Step $j$, for $0\le j<2^{17}$, treats the block with number
$2654435769\cdot j\bmod2^{17}$. The multiplier is odd, so each block is treated exactly once. The steps are grouped into 128 parts of 1024 steps, and
the log has one line for each part.

\emph{Exhaustion.} The program writes the word \texttt{EXHAUSTED} only if all blocks were treated and no word reached length $m$.

\subsection{The starting positions}\label{sec:seed}
By~\eqref{eq:A}, $A(x)$ needs only $\kol$ and the values $P^j(x)$. A short program computes them by counting letters of
$\kol$, without the machine and its table. The first admissible positions are in Table~\ref{tab:seed}. All twelve differences are
negative, so ties play no role here. As a check of the scale: for $\sigma=1$ and $x=6$ the 29 rows have $2375049$ letters in total and the
sum of their $\Delta$ is $27$, so $A(6)=25000\cdot27-2375049=-1700049$. For $\sigma=-1$ and $x=8$ the numbers are $3256580$ and $126$, and
$A(8)=-25000\cdot126-3256580=-6406580$.

\begin{table}[ht]
\caption{The two starting positions. The state $s_{a_0}$ is given as an integer.}
\label{tab:seed}
\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$\sigma$ & $a_0$ & state & $A(a_0)$ & $A(a_0)-A(a_0-j)$ for $j=1,\dots,6$\\
\midrule
$1$ & 6 & 182158523 & $-1700049$ & $-530332$, $-1016695$, $-2170259$,\\
&&&& $-3296887$, $-975020$, $-1700049$\\
$-1$ & 8 & 120580405 & $-6406580$ & $-3564494$, $-3356531$, $-4186863$,\\
&&&& $-3923226$, $-3676790$, $-3303418$\\
\bottomrule
\end{tabular}
\end{table}

\section{Results of the run, and how to repeat it}\label{sec:results}

Both runs ended normally with no open pair. Table~\ref{tab:run} gives the counts. Together with
Section~\ref{sec:why} and Table~\ref{tab:seed} this proves Proposition~\ref{prop:comp}, and so Theorem~\ref{thm:main}.

\begin{table}[ht]
\caption{The complete runs for $d=29$, $q=25000$, $h=6$, $m=4096$, $t=5$.}
\label{tab:run}
\begin{tabular}{@{}lrr@{}}
\toprule
& $\sigma=1$ & $\sigma=-1$\\
\midrule
states treated & $536{,}870{,}912$ & $536{,}870{,}912$\\
triples $(s,u,v)$ with $\abs v=5$ (\texttt{gate}) & $1{,}653{,}521{,}786$ & $1{,}673{,}317{,}507$\\
triples $(s,u,v)$ with $\abs v>5$ (\texttt{live}) & $376{,}428{,}032{,}025$ & $373{,}370{,}289{,}558$\\
greatest length of $v$ & $1023$ & $999$\\
greatest cost of a $v$ with $\abs v>5$ & $112{,}114{,}755$ & $108{,}918{,}742$\\
open pairs & $0$ & $0$\\
time with four threads, in seconds & $3285$ & $2870$\\
\bottomrule
\end{tabular}
\end{table}

The proof uses only two rows of the table: all states were treated, and no pair is open. The greatest cost is taken over the
triples counted in \texttt{live} only. The other numbers are for comparison with other programs. A triple is counted for each
state, each past and each length of $v$ separately. Since the longest words have $1023$ and $999$
letters, the hypothesis already holds with $m=1024$ and $m=1000$. The greatest costs do not replace
$(2m+a_0)R$ in~\eqref{eq:passage}, because they leave out short words and the piece before $a_0$.

\emph{How to repeat it.} The table for 29 stages takes $8$~GiB. While it is built, the table for 28 stages, $4$~GiB, is also in
memory. The program is one C++ file, \texttt{guard.cpp}. It was compiled with \texttt{g++ -O3 -std=c++20 -fopenmp -march=native}, and the calls are
\begin{center}
\texttt{guard 29 29 25000 1 5 6 4096 0 131072 1024}\\
\texttt{guard 29 29 25000 -1 5 6 4096 0 131072 1024}
\end{center}
The arguments are $d$, the number of counted stages, $q$, $\sigma$, $t$, $h$, $m$, the first step, the end of the steps, and the
number of steps in a part. A run proves the hypothesis if the header shows these arguments, the program ends without error, the last line has \texttt{unresolved=0} and
\texttt{EXHAUSTED}, and the 128 parts cover $0$ to $131072$ without a gap. All of this is needed: a run over a part of the steps ends without error too, with the word
\texttt{PARTIAL}. A log that was cut off, or one left from an older run, does not count. The counts should agree with
Table~\ref{tab:run}.

\emph{Small cases.} A new program can first be compared with Table~\ref{tab:small}. The parameters are again $h=6$, $t=5$, $m=4096$. These
values were computed with \texttt{guard.cpp} and with a short separate program that follows Figure~\ref{fig:code}. The results agree.

\begin{table}[ht]
\caption{Small cases for testing a program.}
\label{tab:small}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$d$ & $q$ & $\sigma$ & \texttt{gate} & \texttt{live} & longest & greatest cost & first admissible $a$\\
\midrule
12 & 300 & $1$ & 10705 & 80934 & 53 & 8413 & 8\\
12 & 300 & $-1$ & 12539 & 75908 & 55 & 8866 & 7\\
14 & 400 & $1$ & 30165 & 146408 & 48 & 15234 & 6\\
14 & 400 & $-1$ & 35384 & 141540 & 46 & 14506 & 8\\
\bottomrule
\end{tabular}
\end{table}

\section{Availability, checks and use of AI}\label{sec:availability}

\emph{The earlier version.} The bound $0.499975\le\liminf f\le\limsup f\le0.500025$ has been public since 18 December 2026 in
the repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/density/density-bound} (first commit \texttt{2c63e56}, 18 December 2026, 01:29 UTC). It
is Theorem~B of the note there and rests on a search without a past, Theorem~A. Version 1.1 (22 December 2026) corrected the end of the proof of
Theorem~B. The statement and the constants did not change. Two separately written programs completed that search with equal totals. An AI
referee checked the proof and repeated the computation for the weaker constant $4\cdot10^{-5}$ in place of $2.5\cdot10^{-5}$.

\emph{The present version.} The bound of Theorem~\ref{thm:main} was obtained on 26 December 2026. It is Theorem~D in version~3 of
the note (29 December 2026). The programs, the logs and the small checks are in the subfolder \path{ppm20}. The file \texttt{guard.cpp} there is the one that made the runs. Its SHA-256 value is
\begin{center}
\small\texttt{ec23e8b67b02ab19907f39e586b8779f98fd1462a0c524c5bb2d0a70f1902a5c}
\end{center}

\emph{The two full searches.} The first is that of \texttt{guard.cpp}, once for each sign, with the results in Table~\ref{tab:run}. The second is
part of the formal proof described below. It uses another program, with another table, another order of the
search and another smoothness test, and it covers all $2^{29}$ states for both signs. It counts live words from length $1$ on. Its totals are $385{,}332{,}589{,}205$ and
$382{,}400{,}555{,}892$. A separate run of \texttt{guard.cpp} with $t=0$ and $m=5$ counted $8{,}904{,}557{,}180$ and $9{,}030{,}266{,}334$ words with at most $5$ letters. The differences are
$376{,}428{,}032{,}025$ and $373{,}370{,}289{,}558$, exactly the totals of Table~\ref{tab:run}. All these counts are in \path{ppm20/evidence}. The proof does not use this agreement. The
greatest lengths and costs in the table were not computed a second time in full.

\emph{Formal proof.} The folder \path{lean} of the repository has a Lean~4 proof of Theorem~\ref{thm:main}, in
\path{PpmFinal.lean}: \texttt{share\_20ppm} says that for every $\varepsilon>0$ the proportion $f(N)$ lies in $[0.49998-\varepsilon,\,0.50002+\varepsilon]$ for all large $N$, and
\texttt{limits\_20ppm} is the statement about the lower and upper limits. There is no hypothesis left. The passage lemma with a past, the step to the
frequency, and the correctness of the search program are proved from Lean's three standard axioms. The search is divided into 512 computations, 256 for each sign, and the two starting positions take one computation each.
These 514 computations are run by \texttt{native\_decide}. So the proof trusts the Lean compiler as well as Lean's kernel. The files were checked one by one; a clean rebuild of
the whole Lean project has not been done yet.

\emph{Smaller checks.} There were three sets of small cases, and in all of them the counts agree with \texttt{guard.cpp}.
\begin{itemize}
\item The four cases of Table~\ref{tab:small}, with \texttt{small.py}, a program written from Figure~\ref{fig:code}.
\item Twenty cases with $4$ to $13$ stages, with \texttt{audit\_small.py}, which works from the definitions and starts before the past instead of reading it backwards.
\item 38 cases with $6$ to $14$ stages, by an AI referee with a program of its own. That program is not in the repository.
\end{itemize}
A further program, \texttt{crosscheck.cpp}, includes \texttt{guard.cpp} and uses its table, so it is not a separate program in full. It first recomputed all $2^{30}$ entries for each sign from
literal expansions and found no difference. It then repeated one of the 128 parts for each sign, with another order of the search and another smoothness test. All counts agree.

\emph{Referees.} Two AI referees read the proof and the programs. Both found the bound right, given the computation. Neither repeated the full
search.

\emph{Use of AI.} The result was discovered with AI research tools, directed by the author. The programs, the formal proof and the text of this
paper were written mainly by AI tools. The referees were AI systems, not people. The author has read the abstract and the introduction, and relies on the Lean
proof, on the programs and on checks by AI referees for the rest. No person has checked the proof or the programs line by
line, and there has been no peer review by a journal.

\end{document}